\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,67,103}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Sharp local stability, extremizers and bias dependence for Boolean degree-one functions on binary matrices},
 pdfauthor={Luca Pezzullo},pdfsubject={Algebraic combinatorics},
 pdfkeywords={bilinear forms graph, Boolean degree one, local stability, extremizers, bias, binary matrices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newcommand{\E}{\mathbb E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\fontsize{16}{19}\selectfont\bfseries
Sharp local stability, extremizers and bias dependence\\[3pt]
for Boolean degree-one functions on binary matrices\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
\textit{University of Padova, Italy}\\[1pt]
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
1 January 2027
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. The system contributed to formulating the results, finding and internally checking the proofs, searching the literature, designing and running supplementary computations, and drafting and revising the manuscript.
\par\medskip
\noindent\textbf{Abstract.}
How small can the Fourier mass above rank one be at a prescribed distance from Boolean degree one? For a Boolean function $f$ on binary matrices, let $\delta$ be the minimum fraction of values that must be changed to obtain a Boolean function of degree at most one. Let $\varepsilon$ be the squared Fourier mass above rank one. We prove a sharp local lower bound for $\varepsilon$ in terms of $\delta$ and the bias $\beta=|\mathbb{E}f-1/2|$. As $\delta$ tends to zero with $\beta/\delta\to b$ and the mean in a fixed compact subinterval of $(1/4,3/4)$, the optimal lower bound on $\liminf\varepsilon/\delta^2$ is $\min\{1+b^2/4,2\}$. We classify the equality cases in the finite inequality. For balanced functions with $\delta\le 2^{-21}$ the sharp bound is $\varepsilon\ge\delta^2$. We also bound the distance to the balanced extremizers in terms of the excess $\varepsilon-\delta^2$ and characterize the exact rules near which linear stability fails as the dimensions grow. At mean $1/4$ we construct examples with $\varepsilon/\delta^2\to3/4$.
\par\medskip
\noindent\textit{MSC 2020.} Primary 05E30. Secondary 43A25.\\
\textit{Keywords.} Bilinear forms graph, Boolean degree one, local stability, extremizers, bias, binary matrices.
\par\endgroup

\newcommand{\cl}{\mathcal C}
\newcommand{\sing}{\mathcal S}
\newcommand{\eps}{\varepsilon}
\newcommand{\bias}{\beta}
\newcommand{\ind}{\mathbf 1}
\section{The local problem and main results}
Let $M$ be uniform on $\F_2^{m\times n}$ with $m,n\ge2$. The rank of a Fourier character $(-1)^{\sum_{ij}D_{ij}M_{ij}}$ is the rank of $D$ over $\F_2$. Write $P$ for orthogonal projection onto the span of the characters of rank at most one, including the constant. A function $u$ has \emph{degree at most one} if $Pu=u$. We use uniform probability throughout.

Fix a nonzero column $x\in\F_2^n$ and a nonzero row $h\in(\F_2^m)^*$. The observations $Y=Mx$ and $Z=hM$ share the bit $c=hMx$. On each level $c=i$, choose a Boolean function of $Y$ alone or of $Z$ alone. The choice may differ between levels. Let $\cl$ consist of all rules obtained this way as $x,h$ vary. For functions with values in $\{0,1\}$ write $d(f,g)=\Pr[f\ne g]$ and take the minimum distance to a class. Set
\[
  \eps=\|(I-P)f\|_2^2,\qquad \delta=d(f,\cl),\qquad \bias=|\E f-1/2|.
\]

\paragraph{Relation to previous work.}
The classification in \cite[Theorem~1.1]{Pez} identifies $\cl$ with the Boolean functions of degree at most one. Theorem~1.3 and Proposition~9.1 of \cite{Pez} give $\eps\le\delta\le8192\sqrt\eps$, with $256$ in place of $8192$ for $\delta\le1/128$. The exponent $1/2$ is optimal even at balance, as witnessed by the examples in \cite[Proposition~6.3]{Pez} with $\eps=\delta^2$ at arbitrarily small positive distances.

We prove that these examples minimize the energy among balanced functions at the same sufficiently small distance. Theorem~\ref{th:bias} gives the sharp bound as a function of the bias and classifies equality. Theorem~\ref{th:near} quantifies how close a balanced near-minimizer is to an extremizer. Theorem~\ref{th:loc} identifies the fixed rules near which $\delta=O(\eps)$ holds uniformly after adding rows and columns. For the explicit class $\cl$ our proofs are independent of the global estimate.

\subsection{Where linear stability fails}
Let $\sing$ consist of all Boolean functions of one observation $Mx$ or $hM$ that are constant on at least one affine hyperplane of the observation space. This includes constants. Write $\sigma=d(f,\sing)$. Pad a fixed rule $u$ to any larger rectangle by ignoring all added rows and columns, and write $u^\uparrow$ for the resulting rule.

\begin{theorem}[Uniform linear stability near a fixed rule]\label{th:loc}
For $0<\delta\le1/128$,
\begin{equation}\label{eq:loc}
             \sigma\le20\delta+128\eps/\delta .
\end{equation}
A rule $u\in\cl$ lies outside $\sing$ if and only if there are $r_u,K_u>0$ such that in every enlargement
\[
           d(f,u^\uparrow)\le r_u\quad\Longrightarrow\quad
           \delta(f)\le K_u\eps(f).
\]
\end{theorem}

Thus if $\delta\to0$ and $\eps=o(\delta)$, the function approaches $\sing$. If also $\bias\to0$, it must approach a bit $hMx$ or its complement, by \eqref{eq:rho} below.

\subsection{The sharp bound at a prescribed bias}
On a bit level, take a column event and a row event of conditional probability $p\le1/8$ each. Their union has probability $2p-p^2$. Keeping only one event incurs the optimal conditional error $d=p(1-p)$ by Lemma~\ref{lem:union}. Write
\[
  u(d)=\frac{1-\sqrt{1-4d}}2,\qquad Q(d)=d+u(d),\qquad 0\le d\le1/8 .
\]
Thus $Q(d)$ recovers the union probability. For two such levels with costs $d+t,d-t$, flipping the bit on the unions gives bias $B(d,t)=\tfrac12(Q(d+t)-Q(d-t))$. For $0<d\le1/16$, this increases strictly with $t\in[0,d]$. Invert until one cost vanishes. For $0\le d\le1/16$ set
\[
 z(d,b)=
 \begin{cases}
  B(d,\cdot)^{-1}(b),&0\le b<B(d,d),\\
  d,& b\ge B(d,d).
 \end{cases}
 \qquad \Phi(d,b)=d^2+z(d,b)^2 .
\]
\begin{theorem}[Sharp local bound]\label{th:bias}
The inequality $\eps\ge\Phi(\delta,\bias)$ holds in each of the following ranges.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
\item $\bias=0$ and $\delta\le2^{-21}$.
\item $\bias\le2^{-13}$ and $\delta\le2^{-23}$.
\item $0<\lambda\le1/4$, $\bias\le1/4-\lambda$ and
$\delta\le 2^{-18}\min(\lambda,2^{-13})^2$.
\end{enumerate}
For $\delta>0$, equality holds precisely for the following functions, with a choice of $x,h$ as above. All event probabilities are conditional on the indicated level.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item[(a)] If $\bias<B(\delta,\delta)$, start with $c$ or its complement. On level $i$ flip it on the union of an event of $Y$ and an event of $Z$, each of probability $p_i$. Up to exchanging levels, $p_0=u(\delta+z)$ and $p_1=u(\delta-z)$, where $z=z(\delta,\bias)$.
\item[(b)] If $\bias\ge B(\delta,\delta)$, start on one level with a constant and flip it on such a union, with both probabilities $u(2\delta)$. On the other level use a Boolean function of either one of the two observations.
\end{enumerate}
\end{theorem}
All probabilities must be realizable on the given finite levels. In (b) the choice on the other level must give the prescribed bias. The thresholds on $\delta$ are sufficient and have not been optimized.

\subsection{The transition and near equality}
At balance, Theorem~\ref{th:bias} gives $\eps\ge\delta^2$. Once $\bias\ge Q(2\delta)/2$, it gives $\eps\ge2\delta^2$ in its range of validity. The scale of the transition is the distance $\delta$ itself.
\begin{cor}[Limiting constants]\label{cor:limit}
Suppose $\delta\to0$ through positive values and the means remain in a compact subinterval of $(1/4,3/4)$. If $\bias/\delta\to b\in[0,\infty]$, then
\[
                  \liminf\frac{\eps}{\delta^2}
                   \ \ge\ \min\{1+b^2/4,2\}.
\]
For each $b$ there are sequences attaining the bound. For any fixed dyadic mean in the open interval other than $1/2$, the value $2$ can be attained exactly with $\delta\to0$.
\end{cor}

The change at $b=2$ reflects the distribution of the error between the two levels. In case (a) of Theorem~\ref{th:bias} the conditional costs are $\delta+z$ and $\delta-z$. In case (b) one level accounts for the entire error. The transition at finite distance occurs at $\bias=Q(2\delta)/2=2\delta+O(\delta^2)$.

\begin{center}
\begin{minipage}{0.96\linewidth}
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(342,116)
\color{black!35}\linethickness{0.35pt}
\put(38,30){\line(1,0){283}}\put(38,94){\line(1,0){283}}
\put(38,46){\line(1,0){86}}\put(124,19){\line(0,1){27}}
\put(210,19){\line(0,1){75}}
\color{black}\linethickness{0.55pt}
\put(38,19){\vector(1,0){289}}\put(38,19){\vector(0,1){89}}
\put(6,89){\makebox(24,10)[r]{$2$}}
\put(6,41){\makebox(24,10)[r]{$5/4$}}
\put(6,25){\makebox(24,10)[r]{$1$}}
\put(33,3){\makebox(10,9){$0$}}\put(119,3){\makebox(10,9){$1$}}
\put(205,3){\makebox(10,9){$2$}}\put(291,3){\makebox(10,9){$3$}}
\put(295.9,17){\line(0,1){2}}\put(332,16){$b$}
\color{link}\linethickness{1.35pt}
\qbezier(38,30)(124,30)(210,94)
\put(210,94){\line(1,0){111}}
\put(38,30){\circle*{3.5}}\put(124,46){\circle*{3.5}}\put(210,94){\circle*{3.5}}
\put(65,67){\makebox(72,10){$1+b^2/4$}}
\put(229,99){\makebox(68,10){$2$}}
\end{picture}
\par
\refstepcounter{figure}\label{fig:limit}
\smallskip
\noindent\textbf{Figure~\thefigure.} Sharp lower bound on $\liminf\eps/\delta^2$ as a function of $b=\lim\bias/\delta$ in Corollary~\ref{cor:limit}. At $b=1$ the bound is $5/4$.
\end{minipage}
\end{center}

At balance let $\mathcal E$ consist of the functions in Theorem~\ref{th:bias}\textup{(a)} with all four probabilities equal to some $p\in(0,1/8]$, in the dimensions of $f$. The events may differ between levels. Each such function has $\delta=p(1-p)$ and $\eps=p^2(1-p)^2$.

\begin{theorem}[Distance to equality]\label{th:near}
Let $f$ be balanced, $0<\delta\le2^{-22}$ and $R=\eps-\delta^2\le\delta^2/16$. Then
\[
                         d(f,\mathcal E)\le 10R/\delta .
\]
The order of this estimate is sharp even along sequences with $R/\delta^2\to0$.
\end{theorem}

\paragraph{Related results.}
The classical theorem of Friedgut, Kalai and Naor~\cite{FKN} compares a Boolean function on the cube to a dictator or a constant. Rubinstein and Safra~\cite[Corollary~4.1]{RS} treat disjoint blocks of coordinates. Filmus~\cite[Theorem~1.5]{Sn} obtains a linear bound on permutations for means bounded away from zero and one. Filmus, Li and Minzer~\cite[Theorem~1.3]{FLM} work on the full binary Grassmann scheme. On the binary bilinear forms graph, studied in \cite[Section~6]{FI}, the row and column observations overlap in one bit. This permits quadratic energy cost even at balance.

\paragraph{Proof strategy.}
Sections~\ref{sec:con} and~\ref{sec:local} use conditional means to locate the exact rules near which linear stability can fail. The key step is to reduce a general function to unions of two events while retaining the leading constant. Section~\ref{sec:opt} solves the optimization for unions, and Section~\ref{sec:reduction} proves that departures from this form incur a quantitative penalty. Section~\ref{sec:round} uses the penalty to reach an exact extremizer. Sections~\ref{sec:quarter} and~\ref{sec:global} show why the density and distance conditions matter. All proofs are analytic or combinatorial.

\section{Concentration of a sparse signed error}\label{sec:con}
The argument starts from the fourth moment and the conditional profiles used in \cite[Sections~9 and~10]{Pez}. We need a version for an arbitrary signed error. In Section~\ref{sec:reduction} the function subtracted from $f$ will itself have Fourier mass above rank one.

We give the Fourier details used below. Two distinct nonzero column directions give independent observations, as do two distinct nonzero row directions. A row and a column observation are independent and uniform on their respective affine hyperplanes conditional on $c$. These statements follow by changing bases and exposing rows and columns. They include the fact that conditioning on one column observation imposes just one scalar constraint on any row observation.

For $D$ taking values in $\{-1,0,1\}$ write
\[
 t=\E D^2,\quad G=PD,\quad \gamma=\E D,\quad T=G-\gamma,\quad
 v=\E T^2,\quad \eta=\E(D-G)^2 .
\]
Write $a_x=\E[D\mid Mx]$ and $b_h=\E[D\mid hM]$ as random variables, also called profiles. They are unchanged if $D$ is replaced by $G$. Set $A_x=a_x-\gamma$ and $B_h=b_h-\gamma$. Sums over directions omit zero. The next lemma records the two estimates from \cite[Lemmas~2.2 and~10.1]{Pez} that we need. We include the short proofs.
\begin{lemma}[Fourth moment and fibre variance]\label{lem:mom}
One has $\sum_x\E A_x^2=\sum_h\E B_h^2=v$ and
\begin{equation}\label{eq:mom}
 \E T^4\le 7v^2+2\sum_x\E A_x^4+2\sum_h\E B_h^4 .
\end{equation}
On every fibre $Mx=y$ or $hM=z$, the conditional variance of $G$ is at most $2t$.
\end{lemma}
\begin{proof}
A nonzero rank-one index has a unique factorization $h^\top x^\top$. Each of the two ways of grouping the coefficients of $T$ therefore gives an orthogonal decomposition. Apply Parseval to $T^2$. Its constant contributes $v^2$. A rank-two index is the sum of two rank-one indices in exactly six ordered ways, since choosing a basis for its image fixes both remaining factors. Cauchy--Schwarz followed by summation gives at most $6v^2$ from rank two. At a rank-one index the two summands in a decomposition share a factor, either $x$ or $h$, determined by the index. The coefficient is the sum of the corresponding coefficients of $A_x^2$ and $B_h^2$. Squaring and summing proves \eqref{eq:mom}.

In coordinates where $Mx$ is the first column, a nonzero character on the free columns has at most two rank-one lifts, since the deleted column is zero or the unique nonzero vector spanning the remaining column space. The squared sum of the two signed coefficients is at most twice their squared mass. Parseval on the fibre gives the variance bound. Transposition gives the row version.
\end{proof}

The next argument adapts the intermediate-value estimate of \cite[Lemma~9.2]{Pez} and the fourth-moment step in the proof of \cite[Proposition~9.1]{Pez}. We retain the dependence on the gap $\kappa$ from the extreme profile values. This will allow the mean to vary.

\begin{lemma}[Large profiles and a gap estimate]\label{lem:large}
If $0<t\le1/128$ and $\eta\le t/256$, on at least one side we have
\[
         t/14<L=\sum_x\Pr[|a_x|>3/4]<2t
\]
or the analogous assertion for $b_h$. Moreover, if $0<\kappa\le1/4$, $t\le\kappa^2/8$ and every profile has modulus at most $1-\kappa$, then
\begin{equation}\label{eq:gap}
                         \eta\ge\kappa^2t/16 .
\end{equation}
\end{lemma}
\begin{proof}
Since $|\gamma|\le t$ and $\E TD=v=t-\gamma^2-\eta\ge(63/64)t$, H\"older's inequality gives $\E T^4\ge v^4/t^3>0.93t$. If on both sides the sum of probabilities of profiles of modulus at least $1/4$ were at most $t/7$, splitting at this threshold in \eqref{eq:mom} would give
\[
 \E T^4/t\le7/128+4(1/4+1/128)^2+(4/7)(129/128)^4<0.92.
\]
Use the side exceeding $t/7$, say the columns.

On a fibre with conditional mean $a$, one has $\E[|D-a|\mid Mx]\ge2|a|(1-|a|)$. For $a\ge0$ use twice the mean of the positive part of $D-a$ and $\Pr[D=1\mid Mx]\ge a$. For $a<0$ change sign. On $1/4\le|a|\le3/4$, subtracting the conditional mean of $|G-a|$ costs at most $\sqrt{2t}$ by Lemma~\ref{lem:mom}. Thus $\E[|D-G|\mid Mx]\ge1/4$ there.

If $N$ counts these intermediate events and $s=\E N$, pairwise independence gives $\E N^2\le s+s^2$. Thus
\[
 s/4\le\E[N|D-G|]\le\sqrt{(s+s^2)\eta},\qquad
 s\le16\eta/(1-16\eta)\le17\eta .
\]
It follows that $L>t/7-17t/256>t/14$ and $L\le v/(3/4-t)^2<2t$.

For \eqref{eq:gap} it suffices to consider $t>0$ and $\eta\le t/256$. On the large events just found, the same subtraction gives at least $3\kappa/2-\sqrt{2t}\ge\kappa$. Counting these events instead yields $\eta\ge\kappa^2 L/(1+L)\ge\kappa^2t/16$.
\end{proof}

\section{Localization and exact costs of unions}\label{sec:local}
The majority observation preceding \cite[eq.~(9.2)]{Pez} constrains a closest rule on a fibre with a large error. We use that constraint to estimate the distance from the rule to $\sing$.

\begin{proof}[Proof of \eqref{eq:loc}]
Choose a closest $u\in\cl$ with directions $x_0,h_0$. Apply Section~\ref{sec:con} to $D=f-u$, so $t=\delta$ and $\eta=\eps$. If $\eps>\delta/256$, use $\sigma\le1/2$. Otherwise take the column side in Lemma~\ref{lem:large}, transposing if necessary, and put $\tau=d(u,\sing)$. We claim that on every fibre $Mx=y$ with $|a_x|>3/4$,
\begin{equation}\label{eq:tau}
                            \tau\le1-|a_x| .
\end{equation}
Complementing both functions on the entire space if needed, take $a=a_x(y)>0$. Let $L_y=\{h_0Mx=h_0y\}$. If $x=x_0$ and this level used the column, optimality would require a majority value on the fibre, giving $|a|\le1/2$. Thus this level uses the row. Its mean on the level equals its mean on the fibre and is at most $1-a$. Setting the rule to zero on the level gives a member of $\sing$ at cost at most $(1-a)/2$.

If $x\ne x_0$, write $u=U(Mx_0)+V(h_0M)$ by extending the choices by zero off their levels. Their supports are disjoint, and
\[
 \Pr[U=1]+2\Pr[V=1,L_y]=\E[u\mid Mx=y]\le1-a .
\]
Keeping only $V\ind_{L_y^c}$ proves \eqref{eq:tau}. Complementation preserves the distance to $\sing$.

Write $E_x=\{|a_x|>3/4\}$. On each large fibre the chance that $D$ differs from the sign of $a_x$ is at least $(1-|a_x|)/2\ge\tau/2$. The conditional probability of all other large events taken together is at most $L$ by pairwise independence of columns. On the disjoint pieces $E_x\setminus\bigcup_{x'\ne x}E_{x'}$ use
\[
       (D-G)^2\ge (D-a_x)^2/2-(G-a_x)^2 .
\]
When $D$ differs from the sign, $|D-a_x|\ge3/4$. For the subtracted term use the variance bound on the full fibre. Summation gives
\[
 \eps\ge L\left[\frac9{32}\left(\frac{\tau}2-L\right)-2\delta\right],
 \qquad
 \sigma\le\delta+2L+\frac{128}9\delta+\frac{64\eps}{9L}.
\]
Using $\delta/14<L<2\delta$ gives $\sigma\le20\delta+100\eps/\delta$ in this case, proving \eqref{eq:loc}.
\end{proof}

In \cite[Proposition~6.3]{Pez}, the same two events flip the bit on both levels, with probabilities up to $1/2$. Here we allow the events to vary with the level, or to occur on only one level. We use the smaller probability range below to compare against every competing pair separately on each level.

\begin{lemma}[Cost on one bit level]\label{lem:union}
Fix $x,h$. On a level $c=i$, start from a constant and flip it on $A\cup B$, where $A$ depends on $Y$ and $B$ on $Z$. Write $p,s\le1/8$ for their conditional probabilities and
\[
 d_i=\min\{p(1-s),s(1-p)\},\qquad q_i=p+s-ps .
\]
Every rule in $\cl$ has conditional error at least $d_i$ on this level. A rule using $x,h$ attains it. If on each level the function is of this form or is a function of $Y$ alone or $Z$ alone, its distance to $\cl$ is the average of the two costs. Its energy $\eps$ is the average of the terms $p(1-p)s(1-s)$. A level using a single observation contributes zero to both averages.
\end{lemma}
\begin{proof}
Keeping $A$ alone costs $s(1-p)$ and is optimal given $Y$. The row calculation is symmetric. For a competing pair $x',h'$, condition on the original level and on $Mx'$ with $x'\ne x$. Then $Y$ retains its conditional distribution and $Z$ is subject to at most one further binary constraint. The union has probability at most $p+2s<1/2$. Hence one can replace any prediction using this direction by the original constant on the level without increasing conditional error. This comparison is valid because the choice of direction is fixed on each fibre of the observation used. Apply the transpose argument to $h'\ne h$. If one direction matches, after replacement the decision on the original level is a function of that observation, since it determines the competing switch. If both match the switch is fixed, and if neither matches only a constant remains. This proves the claimed lower bound against all pairs. The two optimal choices for the given pair are compatible across levels.

For a union on level $i$ with initial bit $b_i$, the contribution to $(I-P)f$ vanishes off the level and on it equals
\begin{equation}\label{eq:high}
            -(-1)^{b_i}(\ind_A-p)(\ind_B-s) .
\end{equation}
To see this, expand $\ind_{A\cup B}=\ind_A+\ind_B-\ind_A\ind_B$. After centring the product and inserting the level indicator, each term other than the centred product depends on one observation. The displayed product extended by zero has conditional mean zero given $Y$ and given $Z$. In coordinates where these are the first column and first row, its Fourier indices vanish outside their union of positions. A rank-one matrix supported there lies entirely in the first column or entirely in the first row. Both possibilities have zero coefficient. Squaring \eqref{eq:high} and using conditional independence proves the energy formula.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:loc}]
For $u\in\cl\setminus\sing$ put $a=\min\{d(u,\sing),\Pr[u=0]/2,\Pr[u=1]/2\}>0$. Then $d(u^\uparrow,\sing)\ge a$. For a column rule in $\sing$ using a new input coordinate, its observation is independent of the old block. Otherwise freeze the new components of the observed column. If the hyperplane functional has nonzero old part, the frozen rule belongs to the old $\sing$. If that part is zero, half the frozen rules are constant. The row argument is identical. When $d(f,u^\uparrow)\le a/100$, we have $\delta\le a/100$ and $\sigma\ge99a/100$. Equation~\eqref{eq:loc} gives $\delta\le256\eps/a$, also true for $\delta=0$.

For $u\in\sing$, choose $x,h$ so that $u$ uses one of their observations and is constant on one level. Add $k\ge3$ rows and columns, padding the directions by zero. On this level flip the constant if the new components of $Y$ all vanish or the new components of $Z$ all vanish. With $p=2^{-k}$ the distance to $u^\uparrow$ is $(2p-p^2)/2$. Lemma~\ref{lem:union} gives $\delta=p(1-p)/2$ and $\eps=p^2(1-p)^2/2$. Hence $\eps/\delta\to0$.
\end{proof}

\section{Optimizing the two levels}\label{sec:opt}
Call $hMx$ and its complement \emph{signed bits}. Let $g$ be obtained by flipping a signed bit on a union as in Lemma~\ref{lem:union} on each level. Write $p_i,s_i,d_i,q_i$ for the parameters on level $i$ and $a=(d_0+d_1)/2=\delta(g)$. Then
\begin{equation}\label{eq:cost}
 \bias(g)=|q_0-q_1|/2,\qquad
 \eps(g)=\tfrac12\sum_{i=0}^1\big(d_i^2+d_i|p_i-s_i|\big).
\end{equation}
Indeed, $p_i(1-p_i)s_i(1-s_i)$ is the product of $p_i(1-s_i)$ and $s_i(1-p_i)$, whose difference is $p_i-s_i$. Thus unequal probabilities have an explicit cost on each level. The next lemma compares this cost with the cost of shifting error between levels.

\begin{lemma}\label{lem:opt}
For $a\le1/16$, $\eps(g)\ge\Phi(a,\bias(g))$. Equality for $a>0$ has exactly the forms in Theorem~\ref{th:bias} within this class of unions.
\end{lemma}
\begin{proof}
Order the levels so $q_0\ge q_1$. This need not order the costs. Put $t=(d_0-d_1)/2$ and $z=z(a,\bias(g))$, and extend $B(a,t)$ to negative $t$ by oddness. Write $v_i=\max(p_i,s_i)$ and $w_i=\min(p_i,s_i)$. Then $d_i=w_i(1-v_i)$, so $v_i\ge u(d_i)$. With $e_i=v_i-u(d_i)$,
\[
 q_i=Q(d_i)+e_i,\qquad
 v_i-w_i=e_i\left(1-\frac{u(d_i)}{1-v_i}\right)\ge\tfrac67 e_i.
\]
If $t\ge z$, the mean of the squared costs is $a^2+t^2\ge a^2+z^2$. If $t<z$, use $\partial_t B\ge2$ to obtain
\[
 e_0\ge e_0-e_1=2(\bias(g)-B(a,t))\ge4(z-t).
\]
Thus
\[
 \tfrac12 d_0(v_0-w_0)\ \ge\ \tfrac{12}7(a+t)(z-t)
 \ \ge\ (z+t)(z-t).
\]
Adding $t^2$ gives the required $z^2$ in \eqref{eq:cost}. The last comparison is strict if $a+t>0$.

For equality either $t=z$ or $t=-a$ and $z=a$. Every level with $d_i>0$ then has $p_i=s_i$. If $z<a$ both levels are positive and these probabilities are forced. If $z=a$ only one level has positive cost and on the other at least one event is empty. The converse follows from \eqref{eq:cost}.
\end{proof}

\begin{lemma}\label{lem:lip}
On $0\le d,d'\le1/16$, $b,b'\ge0$,
\[
 |\Phi(d,b)-\Phi(d',b')|
 \le\max(d,d')\big(4|d-d'|+|b-b'|\big).
\]
\end{lemma}
\begin{proof}
Since $Q'(s)=1+(1-4s)^{-1/2}\ge2$, we have $\partial_t B\ge2$ and $|\partial_d B|\le\partial_t B$. Implicit differentiation before truncation shows that $z$ is $1$-Lipschitz in $d$ and $1/2$-Lipschitz in $b$ separately. These bounds persist on the branch $z=d$ and across its boundary by continuity, since $B(d,d)=Q(2d)/2$ is increasing. Use $0\le z\le d$ and the difference of two squares.
\end{proof}

\section{From an arbitrary function to the two levels}\label{sec:reduction}
We will choose $g$ by conditional majorities and bound the penalty for differing from $g$. First let $g$ flip the constant $b_i$ on a union on one or both levels and use an arbitrary function of $Y$ or $Z$ on any remaining level. Let $D=f-g$, $\theta=d(f,g)$ and $r$ be an upper bound on the conditional event probabilities on the union levels. Then
\begin{equation}\label{eq:charging}
 \eps(f)\ge\eps(g)+\|(I-P)D\|_2^2-2r\theta .
\end{equation}
Indeed, on a union level put $w=f\oplus b_i$, where $\oplus$ denotes addition modulo two. By \eqref{eq:high},
\[
 D(I-P)g=-(w-\ind_{A\cup B})(\ind_A-p)(\ind_B-s).
\]
If $w=1$ off the union, the product is $-ps$. If $w=0$ and exactly one of $A,B$ occurs, it is $-(1-p)s$ or $-p(1-s)$. On the intersection with $w=0$ it is nonnegative. It vanishes when $f=g$ and also on a single-observation level. This proves \eqref{eq:charging} by orthogonality.

\subsection{Near a signed bit}
Write $\rho$ for the minimum distance to a signed bit. We have
\begin{equation}\label{eq:rho}
                     \rho\le 2\sigma+\bias .
\end{equation}
Indeed, for $u\in\sing$ a signed bit agreeing with the constant on the indicated level differs from $u$ on a fraction $|\E u-1/2|$ of the whole space. Apply the triangle inequality to a closest $u$.

\begin{prop}\label{prop:bit}
Suppose $\rho\le1/4096$. After complementing $f$ if necessary, let $c=hMx$ be a closest bit. Put $w=f\oplus c$ and
\[
  A=\{\E[w\mid Y]\ge1/2\},\qquad B=\{\E[w\mid Z]\ge1/2\},
  \qquad g=c\oplus\ind_{A\cup B}.
\]
Then with $\theta=d(f,g)$,
\begin{align}
 \eps(f)&\ge\Phi(\delta,\bias)+\theta/4096,\label{eq:phigap}\\
 \eps(f)-\delta^2
 &\ge\frac{3\theta}{4096}+\frac{(d_0-d_1)^2}4+
                  \frac12\sum_{i=0}^1d_i|p_i-s_i| .\label{eq:rest}
\end{align}
\end{prop}
\begin{proof}
Each event has probability at most $2\rho$ and conditional probabilities at most $4\rho$. Hence $\theta\le5\rho$. For $D=f-g$ the conditional means given $Y$ have modulus at most $1/2$. On $A$ the flip is predicted with certainty and its true probability is at least $1/2$. Off $A$ the predicted probability is $s_i$ and the true probability is less than $1/2$. The row case is symmetric.

Given $Mx'$ with $x'\ne x$, the bit is uniform. The probability of $A$ is unchanged and that of $B$ is at most twice its unconditional value. Thus the mean of $g$ is within $6\rho$ of $1/2$, and the profile of $D$ has modulus at most $1/2+6\rho<3/4$. The same holds for other row directions. Since $\theta\le5/4096<1/128$, Lemma~\ref{lem:large} with $\kappa=1/4$ and \eqref{eq:charging} give
\[
            \eps(f)\ge\eps(g)+(1/256-8\rho)\theta .
\]
Here $\delta\le\rho$ and $a=\delta(g)\le\Pr[A]\le2\rho$ by Lemma~\ref{lem:union}. As $|a-\delta|\le\theta$, replacing $a^2$ by $\delta^2$ costs at most $3\rho\theta$. This proves \eqref{eq:rest} by \eqref{eq:cost}. For \eqref{eq:phigap}, if $\theta\le2\rho/5$, then $a\le7\rho/5$. Lemmas~\ref{lem:opt} and~\ref{lem:lip}, with $|\bias(g)-\bias|\le\theta$, give
$\eps(g)\ge\Phi(\delta,\bias)-7\rho\theta$.
If $\theta>2\rho/5$, use $\Phi(\delta,\bias)\le2\rho^2\le5\rho\theta$ and $\eps(g)\ge0$. In both cases $1/256-15\rho\ge1/4096$ suffices.
\end{proof}

\subsection{One nearly constant level}
\begin{prop}\label{prop:one}
Assume $0<\kappa\le2^{-13}$, $\kappa\le\bias\le1/4-\kappa$ and $\sigma\le\kappa^2/512$. Then $\eps\ge2\delta^2$. Equality with positive distance has form (b) of Theorem~\ref{th:bias}.
\end{prop}
\begin{proof}
After transposition and complementation take a closest member of $\sing$ given by $Z=hM$ and zero on a level $L$ of $hMx$. Its mean is at most $1/2$, so $\sigma<\kappa$ implies
\[
             1/4+\kappa\le\E f\le1/2-\kappa .
\]
On $L^c$ let $C$ be the event that the conditional mean of $f$ given $Z$ is at least $1/2$. Take $C$ empty on $L$. This majority rule has $d(f,\ind_C)\le\sigma$, so
\[
                1/4+\kappa-\sigma\le\Pr[C]\le1/2-\kappa+\sigma.
\]
On $L$ use the two majority events $A,B$ of $f$ given $Y,Z$, respectively, extended by the empty set to $L^c$. Both have probability at most $2\sigma$ and conditional probability at most $4\sigma$ on $L$. Put $g=\ind_{C\cup A\cup B}$ and $\theta=d(f,g)\le5\sigma$.

We verify that every profile of $D=f-g$ has modulus at most $1-\kappa$. For $Z$ and for $Y$ on $L$, the majority argument of Proposition~\ref{prop:bit} gives $1/2$. Given $Y$ off $L$, the mean of $g$ is $2\Pr[C]\in[\kappa,1-\kappa]$. Given $Mx'$ for $x'\ne x$, the row $Z$ is uniform on a hyperplane transverse to the one defining $L$. Thus
\[
  2(\Pr[C]-1/4)\le\E[g\mid Mx']\le1/2+6\sigma .
\]
Indeed, if $K$ is the conditioning hyperplane, then $\Pr[C\cap K^c]\le\Pr[L^c\cap K^c]=1/4$ under the original measure. Also $\Pr[C\mid K]\le1/2$, and the two other events add at most $2\sigma+4\sigma$. Given $h'M$ for $h'\ne h$, $C$ retains its probability and the other events add at most $6\sigma$. These intervals lie in $[\kappa,1-\kappa]$.

By \eqref{eq:gap} and \eqref{eq:charging},
\[
        \eps(f)\ge\eps(g)+(\kappa^2/16-8\sigma)\theta .
\]
If $p,s$ are the probabilities on $L$ and $d_L$ its cost, Lemma~\ref{lem:union} gives $a=\delta(g)=d_L/2\le2\sigma$ and $\eps(g)=2a^2+d_L|p-s|/2$. Since $\delta\le\sigma$ and $|a-\delta|\le\theta$,
\[
       \eps(f)\ge2\delta^2+\tfrac12 d_L|p-s|+(\kappa^2/32)\theta .
\]
Equality at positive distance forces $f=g$ and $p=s=u(2\delta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bias}]
We can assume $\delta>0$ and $\eps\le\Phi(\delta,\bias)\le2\delta^2$. In range 1, \eqref{eq:loc} and \eqref{eq:rho} give $\rho\le296\delta<1/4096$. In range 2 they give $\rho\le\bias+552\delta<1/4096$. Proposition~\ref{prop:bit} proves the bound and forces $\theta=0$ at equality. Lemma~\ref{lem:opt} applies.

In range 3 set $\kappa=\min(\lambda,2^{-13})$. If $\bias\le2^{-13}$ use range 2. Otherwise $\sigma\le276\delta\le\kappa^2/512$, and $B(\delta,\delta)\le3\delta<\bias$. Proposition~\ref{prop:one} applies. Conversely Lemma~\ref{lem:union} gives the claimed values in both forms, including the boundary $\bias=B(\delta,\delta)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:limit}]
Uniformly for $0\le t\le d\to0$, $B(d,t)=2t+O(d^2)$. It follows that $z(\delta,\bias)/\delta\to\min\{b/2,1\}$. Theorem~\ref{th:bias} gives the lower bound.

For $0\le b<2$, take type (a) with dyadic probabilities $p_0,p_1$ asymptotic to $(1+b/2)s,(1-b/2)s$, respectively, as $s\downarrow0$. Here and below the dimensions can grow to realize any specified dyadic probabilities on the levels. For $b=0$ take $p_0=p_1$. For $2\le b<\infty$ use a union with both probabilities $p$ on the zero level and flip the bit on a single row event of conditional probability $r$ on the one level. Choose $p$ dyadic tending to zero and $r$ dyadic with $r/p\to 2+b$ and $r\ge2(2p-p^2)$. Then $\delta=p(1-p)/2$ and $\bias=(r-2p+p^2)/2$. For a fixed dyadic mean $\mu\in(1/4,1/2)$ take $r=1-2\mu+2p-p^2$ for small $p$. This also realizes $b=\infty$. Complement for the other half of the interval.
\end{proof}

\section{Rounding to equality}\label{sec:round}
\begin{proof}[Proof of Theorem~\ref{th:near}]
Since $\eps\le2\delta^2$, \eqref{eq:loc} and \eqref{eq:rho} give $\rho\le552\delta<1/4096$. Using \eqref{eq:rest} and $|\delta(g)-\delta|\le\theta$ yields
\[
  \theta\le(4096/3)R,\qquad
  |d_i-\delta|\le\sqrt R+\theta,\qquad
  d_i\ge\delta/2,\qquad |p_i-s_i|\le4R/\delta .
\]
Since $f$ is balanced, $|q_0-q_1|\le2\theta$. For $v=p_i$ or $s_i$,
\[
           |2v-v^2-q_i|\le|p_i-s_i|.
\]
The derivative of $2v-v^2$ is at least $7/4$ on $[0,1/8]$. Hence any two of the four probabilities differ by at most
\[
        \tfrac47(8R/\delta+2\theta)\le6R/\delta .
\]
Of these four probabilities choose one on the coarser grid (meshes $2^{1-m}$ and $2^{1-n}$). It is positive and lies on both grids. Match it by adding or removing points in the other events. Each change costs at most $6R/\delta$ on its own level, hence $3R/\delta$ overall. The new function belongs to $\mathcal E$ and differs from $f$ on a fraction at most $\theta+9R/\delta\le10R/\delta$.

For sharpness use the construction of \cite[Proposition~6.3]{Pez} with the same events on both levels of a bit. Take dyadic probabilities $0<p<s\le1/8$ with $p\to0$ and $s-p=o(p)$. Then $\delta=p(1-s)$ and $R=\delta(s-p)$. For any member of $\mathcal E$ based on the same signed bit and common probability $p'$, on each level the disagreement of the column events survives whenever both row events fail. By independence the error is at least $(3/4)|p-p'|$. Interchanging sides gives $(3/4)|s-p'|$, hence at least $3(s-p)/8$. Another signed bit is at distance at least $1/2$ from the original one, and its own union changes it on at most $15/64$ of the space. The triangle inequality gives the same lower bound for small $p$.
\end{proof}

\section{Three competing directions at density one quarter}\label{sec:quarter}
A set of mass greater than $1/4$ inside a bit level meets every transverse hyperplane, as used in Proposition~\ref{prop:one}. At mass $1/4$ the set can be the intersection of two independent bit levels. This allows three column directions to compete.

\begin{prop}\label{prop:quarter}
Let $x_1,x_2$ be independent input vectors and set $x_3=x_1+x_2$. Write $Z$ for the first row and $s_i=Zx_i$. Let $R_0=\{s_1=s_2=0\}$. With $k\ge5$ further rows, let $A_i$ be the event that $s_i=1$ and the next $k$ entries of $Mx_i$ vanish. Put $p=2^{-k}$ and $q=2p-p^2$. For $f=\ind_{R_0\cup A_1\cup A_2\cup A_3}$ we have
\[
 \E f=\tfrac14+\tfrac34 q,\qquad
 \delta=\tfrac12 p(1-p)+\tfrac14 q,\qquad
 \eps=\tfrac38 p^2(1-p)(2-3p) .
\]
For sufficiently large $n$ we can replace $R_0$ by a subset $R'$ determined by $Z$ of probability $1/4-3q/4$, giving mean $1/4$ with the same $\delta$ and $\eps$.
\end{prop}
\begin{proof}
Off $R_0$ exactly two directions are active. Conditional on $Z$ the corresponding tests of the next $k$ entries are independent with probability $p$. This gives the means. The sum of the four indicators has degree at most one. It overcounts exactly when both active tests succeed. In coordinates on the input plane spanned by $x_1,x_2$, this collision indicator is supported on the three $(k+1)\times2$ matrices having a nonzero first row and all other rows zero. It ignores the remaining coordinates. Among the $(2/p-1)(2/p-2)$ rank-two indices on this block, $(1/p-1)(1/p-2)$ have first row zero. The unnormalized Walsh sum is $3$ on these and $-1$ on the others. Dividing the sum of squares by $(4/p^2)^2$ gives the stated energy.

In either construction $d(f,\ind_{R_0})\le3q/2$. For a competitor using a row direction other than the first, every possible observation has conditional probability at most $1/2$ of $R_0$. Predicting zero on each chosen fibre is optimal against $\ind_{R_0}$ and costs $1/4$. If the row is the first but the column direction lies outside the span of $x_1,x_2$, a level using the column costs $1/8$ against $\ind_{R_0}$, since that observation is independent of the two bits. Both exclusions follow by the triangle inequality, as $1/8-3q/2>p$ for $p\le1/32$. A pure first-row rule costs at least $3q/4$ against $f$.

There remain the three choices $x_i$ paired with the first row. On $s_i=0$, a column choice costs $1/4$ of the whole space against $\ind_{R_0}$, while using the row gives optimal conditional error $q/2$ against $f$. On $s_i=1$, the row has conditional cost $q$. Given $Mx_i$, the other active direction is selected by the first row, and its test still succeeds with probability $p$ independently of the observed column on the remaining rows. Thus the optimal column cost on this level is $p(1-p)$. Averaging proves the formula. The required mass of $R'$ is dyadic.
\end{proof}
Thus $\delta=p-3p^2/4$ and $\eps/\delta^2\to3/4$ both at mean $1/4$ and for means tending to $1/4$ from above. Complementation gives the case of $3/4$. The sharp endpoint constant remains open here.

\section{A global obstruction on six bits}\label{sec:global}
\begin{prop}\label{prop:six}
For a binary $2\times3$ matrix with rows $r,s$ write $t=r+s$. Put
\[
 U=\ind_{\{r_1=0\}}(-1)^{r_2},\qquad
 V=\ind_{\{s_1=0\}}(-1)^{s_3},\qquad
 W=\ind_{\{t_1=0\}}(-1)^{t_2+t_3}.
\]
Then $F=\operatorname{sgn}(U+V+W)$ defines a balanced function $f=(1+F)/2$ with $\delta=5/16$ and $\eps=5/128$.
\end{prop}
\begin{proof}
Given $r$ with $r_1=1$, a single uniform sign is active. If $r_1=0$, half the time $U$ decides. Otherwise two independent uniform signs join it in a majority with mean $U/2$. Thus $\E[F\mid r]=3U/4$ and $\E F=0$. The corresponding means given $s,t$ are $3V/4,3W/4$, since fixing any one of the three rows leaves the other two sign forms independent. The three centred row spaces are orthogonal and exhaust rank one. Hence $\|PF\|_2^2=27/32$ and $\eps=(1-27/32)/4$.

For fixed $(x,h)$, fibrewise majority maximizes correlation with $F$. On each bit level one chooses the larger of the level averages of $|\E[F\mid Mx]|$ and $|\E[F\mid hM]|$. Expanding $U,V,W$ gives the six column indices
\[
         e_2,\ e_2+e_1,\ e_3,\ e_3+e_1,\ e_2+e_3,\ e_2+e_3+e_1 .
\]
They are distinct and each carries one coefficient of modulus $3/8$. Thus for $x\ne e_1$ the column prediction has modulus $3/8$. The row prediction has mean modulus $3/8$ on both levels since the first bit of the selected row is independent of the switch. For $x=e_1$ the column prediction is zero and the row prediction has unconditional mean modulus $3/8$. The best correlation is always $3/8$, giving $\delta=(1-3/8)/2$.
\end{proof}

Thus $\delta^2/\eps=5/2$, so $\delta\le C\sqrt\eps$ requires $C\ge\sqrt{5/2}$ globally even at balance. This improves the lower bound $\sqrt2$ for the unrestricted constant from \cite[Proposition~10.3]{Pez}. The optimal global constants remain open here.

\end{document}